\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The additive Hall\textendash Ho conjecture and deterministic limits for polynomial zeros},pdfauthor={Julius Chandler}}
\newcommand{\leanrepo}{\url{https://github.com/xttglobal/polynomial-zero-evolution}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\DeclarePairedDelimiter{\abs}{\lvert}{\rvert}
\DeclarePairedDelimiter{\norm}{\lVert}{\rVert}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\adj}{adj}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\dd}{\mathrm{d}}
\begin{document}

\title[The additive Hall--Ho conjecture]{The additive Hall--Ho conjecture\texorpdfstring{\\}{ } and deterministic limits for polynomial zeros}
\author{Julius Chandler}
\address{XTT, Dubai, United Arab Emirates}
\email{contact@xtt.com}
\urladdr{https://orcid.org/0009-0002-4023-0380}
\renewcommand{\urladdrname}{{\itshape ORCID}}
\thanks{The results, proofs and Lean formalisation in this paper were produced by AI systems in research directed by the author at XTT}
\date{28 November 2026}

\begin{abstract}
We prove Hall and Ho's additive heat-flow conjecture for polynomial zeros. Let the normalized zero measures of degree-$N$ polynomials $P_N$ converge weakly to a compactly supported probability $\mu$ with globally Lipschitz Cauchy transform $m$. At each fixed complex time $\tau$, the zero measures of $\exp(\tau\partial_z^2/(2N))P_N$, with the same normalization, converge to a compactly supported probability determined by $\mu$ and $\tau$. For $\abs{\tau}\Lip(m)<1$, $p\mapsto p-\tau m(p)$ transports $\mu$ to this law, whose doubled logarithmic potential solves the Hall--Ho Hamilton--Jacobi equation. More generally, a probability singular to the harmonic measure of every bounded plane domain determines both the heat and macroscopic derivative laws without a logarithmic moment assumption. Uniform angular measure on a circle of radius $R$ admits distinct limits at every differentiation fraction $0<t<1$. At nonzero heat times all such sequences have the same limit exactly for $\abs{\tau}\ge y_*R^2$, where $y_*>1$ solves $\log y_*-1+1/(2y_*)=0$. The common law becomes a rotated semicircle at $eR^2$.
\end{abstract}

\maketitle

\section{What the initial measure determines}\label{sec:determines}

Give each zero mass $1/N$, counting multiplicities, where $N$ is the initial degree. A sequence of nonzero degree-$N$ polynomials \emph{prepares} $\mu$ if its zero measures converge weakly to $\mu$. The question is when all preparations give the same output law. Consider uniform area measure on the unit disk. Its Cauchy transform $m(p)=\int(p-b)^{-1}\,\dd\mu(b)$ equals $\overline{p}$ inside and $1/p$ outside by angular integration. The two formulas agree on the circle and their differentials have norm at most one. Splitting a segment at the circle gives $\Lip(m)=1$. For real $\abs{\tau}<1$, Hall and Ho's map $p\mapsto p-\tau m(p)$ thus takes $x+iy$ to $(1-\tau)x+i(1+\tau)y$. The limiting zeros therefore fill the ellipse with semiaxes $1-\tau$ and $1+\tau$ uniformly in area, as Hall and Ho predicted \cite[Conjecture~1.4 and Figure~1]{ref1}. Here every preparation gives that law, even with arbitrarily distant zeros.

Write $D_kP=P^{(k)}/k!$ for the divided derivative and $E_N(\tau)P=\exp(\tau\partial_z^2/(2N))P$ for heat evolution. The derivative zero measure has mass $1-k/N$. For either output $Q$ it suffices to identify the limiting log modulus per degree, since the Riesz measure $\lambda_f=\Delta f/(2\pi)$ of $f=N^{-1}\log\abs{Q}$ is its zero measure. We find this limit first for derivatives, then recover the heat law by adjoining a distant zero of high multiplicity before differentiating.

\begin{theorem}[deterministic universality]\label{thm:universality}
Assume $\mu$ is singular to boundary harmonic measure $\omega_\Omega^a$ for every bounded plane domain $\Omega$ and every $a\in\Omega$. Put
\[
  U(z)=\int\log\left(\frac{\abs{z-b}}{\max(1,\abs{b})}\right)\dd\mu(b).
\]
For every preparation $P_N$ of $\mu$ and every sequence $0\le k_N\le N$ with $k_N/N\to t$, $0<t<1$, the zero measures of $D_{k_N}P_N$ converge weakly to $\lambda_{B_t}$, of mass $1-t$, where
\[
  B_t(w)=\inf_\Gamma\max_{z\in\Gamma}(U(z)-t\log\abs{z-w}).
\]
Here $\Gamma$ ranges over smooth period-one loops, injective on $[0,1)$, winding once positively about $w$. Velocity may vanish, allowing polygons traversed with flat joins. For $k_N=o(N)$ the limit is $\mu$. At limiting fraction one the remaining mass tends to zero.

At each fixed $\tau\in\mathbb{C}$, the zero measures of $E_N(\tau)P_N$ converge weakly to a probability determined by $\mu$ and $\tau$. It equals $\mu$ at zero and $\lambda_{W_h}$ at $\tau=-h<0$, where
\[
  W_h(w)=\inf_\gamma\sup_{z\in\gamma}\left(U(z)+\frac{\Re((z-w)^2)}{2h}\right).
\]
The paths $\gamma\colon\mathbb{R}\to\mathbb{C}$ are continuous, smooth up to the ends of each of finitely many pieces, with tails $y\mapsto c_\pm+iy$ as $y\to\pm\infty$. For $\tau=-he^{2i\theta}$ rotate the input by $e^{-i\theta}$ and the real-time output back by $e^{i\theta}$. With the normalization of \S\ref{sec:normalization}, each barrier agrees almost everywhere with the local $L^1$ limit of the corresponding log modulus per initial degree. If $\mu$ is supported in $\abs{z}\le R$, the derivative limit is supported there and the heat limit in $\abs{z}\le R+2\sqrt{\abs{\tau}}$, even for preparations with outliers.
\end{theorem}

For finite atomic input, H\"agg and Shapiro give this enclosing-loop formula with the ordinary input potential. They normalize by the remaining degree, so off the atoms their output potential equals $B_t/(1-t)$ up to an additive constant \cite[Propositions 2.1 and 2.5, (2.8) and (2.12)]{ref10}.

\begin{theorem}[a sharp circle example]\label{thm:circle}
Uniform angular measure on $\abs{z}=R>0$ determines its heat law exactly when
\[
  \tau=0\quad\text{or}\quad\abs{\tau}\ge y_*R^2,\quad\log y_*-1+\frac{1}{2y_*}=0.
\]
The unique root $y_*>1$ lies below $e$. Write $h=\abs{\tau}$. For $h\ge y_*R^2$, in coordinates rotated to $\tau=-h$ the ordinary output potential equals $\max(\log R,f_h(z))$ at every $z$, where $f_h$ is the potential of the centered real semicircle of variance $h$. The output equals that semicircle exactly for $h\ge eR^2$. At each subcritical nonzero heat time, and at each differentiation fraction $0<t<1$, two preparations with simple roots on the given circle have distinct full-sequence limits.
\end{theorem}

For isotropic limits in an independent-coefficient model, Hall, Ho, Jalowy and Kabluchko prove convergence in probability, transport before the first singularity and the PDE on domains of regular points \cite[Theorems 2.6, 3.3 and 5.2]{ref6}. Their time is $-\tau$. Their Proposition 4.4 gives the entire heat profile of the grid $z^N-R^N$, including its semicircle transition at $eR^2$. Theorem~\ref{thm:circle} identifies when every preparation follows that grid's law. For powers of a fixed polynomial, H\"ofert, Jalowy and Kabluchko obtain the limiting potential from a saddle on a contour with vertical ends and prove the PDE on its regular domain \cite[Theorems~2.2 and~2.9 and Lemma~3.10]{ref7}. For i.i.d.\ roots with $L$-Lipschitz Stieltjes transform and finite logarithmic moment of order $2+\delta$, $\delta>0$, Jalowy proves almost-sure transport at real $0\le-\tau<1/L$ \cite[Theorem~1.1]{ref8}. Assiotis obtains the semicircle almost surely for Ginibre characteristic polynomials at $\tau=-1$ \cite[Corollary~1.3]{ref13}.

For differentiation, B{\o}gvad, H\"agg and Shapiro treat powers of strongly generic polynomials \cite[Theorem~1.1]{ref9}, and H\"agg and Shapiro treat finite root clusters \cite[Theorem~3.1]{ref10}. For roots confined to a compact convex set, Mart\'{\i}nez-Finkelshtein and Rakhmanov deduce convergence of the exterior Cauchy transform from locally uniform convergence of the input transform there \cite[Theorem~1.1]{ref12}. For example, the unit circle's angular measure and a point mass at its center both have exterior transform $1/z$. Hall and Perales compare the grid and Kac derivative limits \cite[\S1.1]{ref11}, using Feng and Yao's Kac law \cite[Theorem~3(2)]{ref14}. Paired with the grid, Jalowy's radial i.i.d.\ theorem gives exact-circle examples almost surely \cite[Theorem~1.5]{ref8}. Section~\ref{sec:circle} gives explicit pairs. O'Rourke proves convergence in probability for radial i.i.d.\ roots with a finite logarithmic moment \cite[Theorem~1]{ref15}. For sublinear orders see \cite[Theorem~1.10]{ref8} and Zhu's almost-sure theorem for arbitrary i.i.d.\ input \cite[Theorem~1.1]{ref16}.

The main results of this paper are formally verified in Lean~4 with Mathlib. The Lean project, with build instructions and a table matching each result to its Lean declaration, is at \leanrepo.

\section{Normalization, compactness and mass}\label{sec:normalization}

A zero at $e^{N^2}$ has mass $1/N$ yet contributes $N+o(1)$ to the monic log modulus per degree at a fixed point. Make $P_N$ monic and divide by the product of $\max(1,\abs{b})$ over its roots. The resulting $u_N=N^{-1}\log\abs{P_N}$ satisfies $u_N(z)\le\log(1+\abs{z})$ and tends to $U$ in $L^1_\loc$. Indeed, the normalized kernel is continuous in $b$ with values in $L^1_\loc$ by translation continuity of the logarithm, and tends uniformly to zero on compact target sets as $b\to\infty$. We use upper semicontinuous subharmonic representatives. For the output logs we use subharmonic compactness. From a locally upper-bounded subharmonic sequence $v_N$ one can extract a subsequence converging in $L^1_\loc$ or tending to $-\infty$ uniformly from above on compacts. In the first case the submean inequality gives $\limsup v_N(z_N)\le v(z)$ whenever $z_N\to z$, where $v$ is the limit. Closed-disk maxima converge at every positive radius. Interior disk means give the lower bound because the radial maximum is continuous by convexity in log radius, so the open-disk supremum equals the closed-disk maximum.

Growth on large disks detects escaping mass. Let $M_\eta(r)$ be the maximum on $\abs{z}\le r$ of the normalized potential of a finite measure $\eta$ on the sphere, with kernel zero at infinity. For $r\ge 1$ its circle mean is $\int_{\mathbb{C}}\log(\max(r,\abs{b})/\max(1,\abs{b}))\,\dd\eta(b)$ and differs from the maximum by at most $\eta(\mathbb{C})\log 2$. Dominated convergence gives $\frac{M_\eta(r)}{\log r}\to\eta(\mathbb{C})$. Suppose the output measures $\nu_N$ converge along a subsequence on the sphere to $\nu$. The disk maximum of the output log per initial degree is $c_N+M_{\nu_N}(r)$, with $c_N$ independent of $r$ and $M_{\nu_N}(r)\to M_\nu(r)$ by the kernel and disk convergence above. Cauchy bounds $c_N$ above for derivatives. For heat, with $b=\max(1,\sqrt{\abs{\tau}})$ and concentric disk sup norms,
\[
  \norm{E_N(\pm\tau)P}_r\le 2\norm{P}_{r+b}.
\]
Cauchy's estimates and $(2j)!/j!\le N^j$ for $2j\le N$ bound the series by a geometric sum of ratio at most $1/2$. The forward bound controls $c_N$ above. The inverse gives $\liminf_N c_N+M_\nu(r+b)\ge M_\mu(r)$, excluding collapse at fixed $r$. Dividing by $\log r$ and letting $r\to\infty$ gives $\nu(\mathbb{C})\ge 1$, hence equality.

For $t<1$ take $r$ large enough that $M_\mu(r)>M_\mu(1)+t\log r$. In $P_N=\sum a_jz^j$ the largest $\abs{a_j}r^j$ is at least $\norm{P_N}_r/(N+1)$. Cauchy on the unit disk then excludes $j<k_N$ eventually. This term gives $\norm{D_{k_N}P_N}_r\ge\norm{P_N}_r/((N+1)r^{k_N})$, excluding collapse. Comparing log rates and letting $r\to\infty$ gives $\nu(\mathbb{C})\ge 1-t$, with equality by degree. Thus tightness for both operators uses only weak input convergence.

\section{Splitting the Taylor series at the derivative order}\label{sec:splitting}

The hypothesis covers every probability $\rho\,\dd A+\sum_jc_j\delta_{a_j}$ with $\rho,c_j\ge 0$. Here $\dd A$ denotes planar area. The carrier witnessing singularity may depend on the domain and the pole. A logarithmic boundary barrier excludes atoms. Wolff's carrier of $\sigma$-finite length \cite[Theorem~1 and Remark~(1)]{ref4} gives singularity to area, which can also be seen directly. Extend the Green function by zero almost everywhere off the domain. At a putative point of positive finite area density of harmonic measure where the extension vanishes, Jensen's formula bounds its dyadic circle means above and below by multiples of $r^2$. Submean bounds it by $O(r^2)$ throughout the half-sized disk. At a density point of the complement its disk mean is therefore $o(r^2)$, contradicting the lower bound. Lebesgue differentiation excludes an absolutely continuous part.

Cauchy's formula bounds the derivative log from above by the height of any enclosing loop. For the reverse inequality we split the Taylor series at order $k$. The high part has a zero of order at least $k$ at the center, while the low part has degree less than $k$. Comparing their limiting log moduli will give enclosing loops whose heights approach the derivative log limit.

\textbf{Contact of the Taylor profiles.} For $P_N=A_N+B_N$ of degrees at most $N$, let $U,u,v$ be noncollapsed local $L^1$ limits of their logs per initial degree, with a common scalar normalization. The triangle inequalities give $M\coloneqq\max(u,v)=\max(u,U)=\max(v,U)$ almost everywhere, hence everywhere by subharmonicity. If $\lambda_U=\mu$ satisfies the harmonic-measure hypothesis, we claim
\[
  \lambda_M\le\lambda_u+\lambda_v.
\]
We first allow an extra charge $\mu$ on the right, then remove it by comparing the two profiles where they coincide with $M$. Put $S=\lambda_u+\lambda_v+\mu$. The minimum of the three profiles is $u+v+U-2M$, and each pairwise minimum is the pair's sum minus $M$. The lower-envelope inequality \cite[Theorem~1]{ref2} of Eremenko, Fuglede and Sodin bounds the charge of the minimum below by the lattice infimum of the pairwise-minimum charges. Hence $S-2\lambda_M\ge S-\lambda_M-(\lambda_u\vee\lambda_v\vee\mu)$, with lattice supremum $\vee$, giving $\lambda_M\le S$. For polynomial profiles the same bound follows by testing the projective curvature of $A,B$ and their Wronskian on the fibers $A,B,A+B$, counting common zeros.

Take a compact subset $K$ of the set where $M=u$ is finite, with both potentials bounded below and $\lambda_M(K)>0$. A nonzero compact subcharge with continuous potential can then be normalized to a probability $\eta$ on $K$.

Before sweeping, equalize the masses of the two sources $\lambda_M$ and $\lambda_u$ by adding suitable multiples of uniform measure on a circle centered at zero, of radius greater than one and enclosing $K$. This circle contributes neither charge nor normalized potential on $K$, so the adjusted source potentials still differ there by a constant.

Sweep each adjusted source onto $K$ (cf.\ \cite[\S1, Theorem~2 and the proof of Lemma~4]{ref2}), retaining its restriction to $K$. For a fixed exterior pole $a$, exhaust the plane by disks of integer radius $R$ and use harmonic measure in the component of $B(0,R)\setminus K$ containing $a$. The ordinary logarithmic potential of $\eta$ is continuous, harmonic off $K$, bounded on $K$ and equal to $\log R+o(1)$ uniformly on the outer circle. Its boundary average equals its value at $a$, so the probability of reaching that circle before $K$ is $O_a(1/\log R)$. By domain comparison the hitting measures restricted to $K$ increase on every Borel set. Their limit thus has mass one. At each radius Harnack comparison gives a common $\mu$-null carrier for poles in each component. The countable union over components and radii carries the limiting hitting measures and hence the swept exterior charge.

Both sweeps now have equal mass and are supported on $K$. Sweeping preserves integrals of differences of continuous logarithmic potentials of probabilities on $K$. Consequently each sweep changes its source potential by a constant there, almost everywhere for charges avoiding logarithmic pole sets. The sweeps themselves avoid these sets and have finite self- and mutual logarithmic interactions by the lower bounds on $K$. Their potential difference is constant almost everywhere for both. Integrating it against their zero-mass difference gives zero energy. Strict definiteness of logarithmic energy on such differences, by integration over Gaussian scales and positivity of the Gaussian Fourier transform, gives equality of the sweeps.

On $K$ this gives $\lambda_M\le\lambda_u$ up to a $\mu$-singular charge. On its $\mu$-null carrier $\lambda_M\le S$ already gives $\lambda_M\le\lambda_u+\lambda_v$. Inner regularity covers both finite branches. On the pole set the inverse maximum principle gives the same inequality (here by truncated logarithmic energies on nested disks, in the spirit of \cite[Theorem~3]{ref3}).

\textbf{Saturation at the center.} Fix a subsequential derivative log limit $V$ at fraction $0<t<1$. At a nonatom $w$ of $\mu$, put $k=k_N$ and split
\[
  P_N=A_N+B_N,\quad A_N=\sum_{j<k}c_{j,N}(z-w)^j,\quad B_N=(z-w)^kH_N.
\]
On a further subsequence extract the log profiles $u,v$ of $A_N,B_N$, allowing collapse for now. Cauchy on the unit disk about $w$ gives local upper bounds for the logs per degree of $H_N$. The low part has charge at most $t$, and the high part, if it survives, has charge at least $t\delta_w$ by its factor. If the low part collapsed, $U=v$ would have an atom at $w$. If the high part collapsed, $U=u$ would have mass at most $t<1$.

Jensen's formula applied to $M\ge U$ gives $\lambda_M(\mathbb{C})\ge 1$ and $\lambda_M(\{w\})=0$. The charge $t\delta_w$ in the high part contributes nothing to $\lambda_M$. Applying the contact inequality off $w$ gives $\lambda_M\le\lambda_u+\lambda_v-t\delta_w$. The right side has mass at most $t+1-t=1$. Since the left side already has mass at least one, equality holds as measures. Thus $u+v-M-t\log\abs{z-w}$ has zero Laplacian and an entire harmonic representative. Off $w$ it equals the minimum of $u_t=u-t\log\abs{z-w}$ and $v_t=v-t\log\abs{z-w}$ pointwise. Indeed its almost-everywhere lower bound for $u_t,v_t$ extends everywhere by upper semicontinuity. Both are then finite with disk means converging in mean absolute deviation to their values, so their minimum has the same Lebesgue values as the harmonic representative. The coefficient bound $u\le C_w+t\log^+\abs{z-w}$ bounds the harmonic function above at infinity. It is a constant $C$, giving
\[
  \min(u_t,v_t)=C,\quad U-t\log\abs{z-w}\le\max(u_t,v_t)\quad(z\neq w).
\]

At every point away from $w$ at least one shifted profile therefore equals $C$. To find a separating loop we need to know which one equals $C$ at the center and which near infinity.

The divided high profile $v_t$ extends subharmonically through $w$ as the log limit of $H_N$. By Jensen, $U$ has disk mean $o(\abs{\log r})$ as $r\downarrow 0$ at this nonatom. As $U$ is bounded above, $U>(t/2)\log r$ on relative area tending to one. There $U-t\log\abs{z-w}$ exceeds the local upper bound of $v_t$, forcing $v_t=C$. Shrinking disk means give $v_t(w)=C$.

\textbf{Control at infinity.} The circle mean $J(r)$ of $U$ about any fixed $w$ equals $\int\log(\max(r,\abs{b-w})/\max(1,\abs{b}))\,\dd\mu(b)$. Hence $\frac{J(r)}{\log r}\to 1$ and $J(s)-J(r)\le\log(s/r)$ for $s\ge r\ge 1$. On $\abs{z-w}=s$ the excess $U-J(s)$ is bounded above by $\int\log(1+\min(s/a,a/s))\,\dd\mu$, $a=\abs{b-w}$, with integrand zero at $a=0$. Dominated convergence makes this $o_r(1)$ uniformly for $s\ge r$. For the reverse bound, average $\log(\max(R,a)/\abs{R-a})$ over $R\in[L,2L]$. Scaling bounds the mean uniformly in $a/L$ by integrability of the logarithmic singularity, and it tends to zero for each fixed $a$. Fubini gives radii $R\to\infty$ with $\inf_{\abs{z-w}=R}U(z)\ge J(R)-o(1)$. There $U-t\log R$ eventually exceeds the exterior bound for $u_t$, forcing $u_t=C$. The maximum principle between successive circles gives $u_t=C$ near infinity.

\textbf{Recovering the derivative.} Choose a large circle where $u_t=C$ and fix $\varepsilon>0$. The inner obstacle consists of $w$ and the points inside with $u_t\ge C+\varepsilon$. The outer obstacle consists of the exterior (including the circle) and the points away from $w$ with $v_t\ge C+\varepsilon$. By upper semicontinuity, $v_t(w)=C$ and $\min(u_t,v_t)=C$, the compact inner obstacle misses the closed outer one. On a sufficiently fine square grid the boundary of the cells meeting the inner obstacle supplies a simple separating circuit about $w$ missing both. Traverse it positively with flat joins. Both shifted profiles are below $C+\varepsilon$ on the circuit, so its height is at most $C+\varepsilon$ and $B_t(w)\le C$.

Cauchy's integral formula on each enclosing loop gives $V(w)\le B_t(w)$ by using the same loop for nearby centers, the compact upper bound and then disk means. Conversely, the coefficient of $(z-w)^{j-k}$ in $D_kP_N$ is $\binom{j}{k}c_{j,N}$. Cauchy bounds the corresponding term of $H_N$ on the half disk by $2^{-(j-k)}\norm{D_kP_N}_r$. Summing and shrinking $r$ gives $C=v_t(w)\le V(w)$. Thus $V=B_t$ at every nonatom. Only the further subsequence for the split depended on $w$, so this identifies the full local $L^1$ limit.

For $k_N=o(N)$, Cauchy gives $V\le U$. First, $\liminf_{s\downarrow 0}B_s(w)\ge U(w)$ almost everywhere. Fix $b<U(w)$ on a good horizontal ordinate as in \S\ref{sec:heat}, so $U(w+x)-(\log x)/4>b$ for large positive $x$. Choose a large good circle of radius $R$ with $U-(\log R)/4>b$ on it. For $0<s\le 1/4$, a loop crossing the circle has height at least $b$, as does an exterior loop since it meets the positive ray. An interior loop has $\max_\Gamma U\ge U(w)$ by subharmonicity and loses at most $s\log R$. This gives the lower limit as $s\downarrow 0$. If $V(w)<a<b<U(w)$ at such a center, on a small disk the order-$k_N$ derivatives have log rate at most $a$. Cauchy on a smaller disk bounds the rate after a further $\lfloor sN\rfloor$ derivatives by $a+Bs$, with $B$ independent of small $s$. The positive-fraction result gives $B_s(w)\le a+Bs$, contradicting the lower limit. Thus $V=U$ almost everywhere, and \S\ref{sec:normalization} gives weak convergence.

\section{Heat flow by adjoining a distant zero}\label{sec:heat}

Fix $h>0$ and $Q_N=E_N(-h)P_N$. Gaussian moments express $Q_N(w)$ as the average of $P_N(w+iy)$ for $y$ real normal of variance $h/N$. Deforming the line to any path defining $W_h$ gives
\[
  Q_N(w)=\sqrt{\frac{N}{2\pi h}}\int_\gamma P_N(z)\exp\left(\frac{N(z-w)^2}{2h}\right)\frac{\dd z}{i}.
\]
On the finite arc use the moving-point upper bound of \S\ref{sec:normalization}. On the tails $u_N(z)\le\log(1+\abs{z})$ is dominated by quadratic decay. The same path works for nearby targets, so disk means give $V(w)\le W_h(w)$ for every heat log limit $V$. Section~\ref{sec:normalization} excludes collapse.

For the lower bound we need to control cancellation in the Gaussian integral. Adjoining a distant zero lets us use the derivative lower bound of \S\ref{sec:splitting}. The multiplicity and midpoint below cancel the linear term in the logarithmic phase and leave the quadratic heat phase. We compare the two polynomials on disks before taking the zero to infinity.

\textbf{An auxiliary derivative.} Fix $w_0$ and take $D>0$ with $q=D^2/(2h)\ge 1$. Put $A=w_0+D$, $m=\lfloor qN\rfloor$, $x=(A+w)/2$ and
\[
  T_N(w)=\frac{\frac{\dd^m}{\dd z^m}\bigl[(z-A)^{2m}P_N(z)\bigr]\big|_{z=x}}{(2m)_m(x-A)^m},\quad
  (2m)_m=\frac{(2m)!}{m!}.
\]
At fixed $D$ the augmented polynomial has degree $K=N+2m$, limiting law $(\mu+2q\delta_A)/(1+2q)$ and differentiation fraction $q/(1+2q)$. The added atom preserves singularity. To apply \S\ref{sec:splitting} at every degree $K$, fill gaps with $(z-A)^{K-j}P_j$, $j=\lceil K/(1+2q)\rceil$, and derivative orders at the same limiting fraction. At $K=N+2m$ the quotient lies in $(N-1,N]$, so $j=N$. In the original scale $1/N$ the augmented input log tends to $U+2q\log\abs{z-A}$. At the midpoint $x_0=w_0+D/2$, let $b_D$ be the infimum over enclosing loops of the maximum of the phase
\[
  \Phi_D(z)=U(z)+q\log\abs*{\frac{(1+y)^2}{1+2y}},\quad y=-\frac{z-w_0}{D}.
\]
This is the derivative phase of \S\ref{sec:splitting} after subtracting $q\log\abs{z-x_0}$ from the augmented input log and $q\log 4+q\log\abs{x_0-A}$ for the denominator, using $N^{-1}\log\binom{2m}{m}\to q\log 4$. Thus when $x_0$ is a nonatom, $b_D$ is the value at $w_0$ of the limiting log profile of $T_N$. The choice of midpoint is visible in $2\log(1+y)-\log(1+2y)=y^2+O(y^3)$ near zero. Multiplying its real part by $q$ gives $\Re((z-w_0)^2)/(2h)+O(1/D)$ on each fixed disk.

\textbf{Finite comparison on disks.} Cauchy on $z=x+(x-A)e^{i\theta}$ writes $T_N(w)$ as the average of $P_N(w+(w-A)(e^{i\theta}-1)/2)$ with weight $\cos^{2m}(\theta/2)$ of mean $4^{-m}\binom{2m}{m}$. Substituting $P_N=E_N(h)Q_N$ gives the symbol
\[
  S_N(w,\xi)=e^{h\xi^2/(2N)}\,\mathbb{E}\exp(v(e^{i\theta}-1)),\quad v=(w-A)\frac{\xi}{2}.
\]
Testing on $e^{z\xi}$ shows that the coefficient of $\xi^j$ multiplies $Q_N^{(j)}(w)$. For $\abs{w-w_0}\le r$, $\abs{\xi}\le LN$, put $\beta=v/m=O_{r,L,h}(1/D)$. Shift the entire periodic integrand to $\theta=s+2i\beta$. The ends cancel. On a small arc about zero the exponent per $m$ is
\[
  2\log\cos\left(\frac{\theta}{2}\right)+\beta(e^{i\theta}-1)=-\frac{s^2}{4}-\beta^2+O(s^4+\abs{\beta}s^2+\abs{\beta}^3).
\]
Its real part is at most $-s^2/8-\Re(\beta^2)+C\abs{\beta}^3$. On the remaining arc continuity from $\beta=0$ bounds the integrand by $e^{-cm}$ in modulus. The angular normalization costs $O(\log m)$ in the log. Now $-\Re(v^2/m)$ cancels $\Re(h\xi^2/(2N))$ up to $O_{r,L,h}(N/D)+O_D(1)$ and $m\abs{\beta}^3=O_{r,L,h}(N/D)$.

Apply Cauchy on $\abs{\xi}=LN$ to the symbol and on the radius-$r$ disk about $w_0$ to $Q_N$. On its half disk $\abs{Q_N^{(j)}(w)}\le j!(2/r)^j\norm{Q_N}_r$. With $L>4/r$ and $j!\le N^j$ for $j\le N$, summation gives
\[
  \norm{T_N}_{r/2}\le 2\exp\left(N\left(\frac{C_{r,h}}{D}+o(1)\right)\right)\norm{Q_N}_r.
\]
Submean on the half disk bounds the auxiliary loop height at $w_0$. On the full disk the moving-point upper bound for $Q_N$ then gives
\[
  b_D\le\max_{\abs{w-w_0}\le r}V(w)+\frac{C_{r,h}}{D}.
\]

\textbf{From loops to paths.} It remains to prove $\liminf_{D\to\infty}b_D\ge W_h(w_0)$ almost everywhere. A loop below the heat barrier would have to cross a large disk from one semicircle to the other. We will extend that crossing to an admissible heat path whose height is still below the barrier.

By Fubini, almost every horizontal ordinate satisfies $\int\log^-\abs{\Im(b-w_0)}\,\dd\mu(b)<\infty$. The loss of $U(w_0\pm s)$ below $J(s)$ is at most $\log 2$ off the annulus $s/2\le\abs{b-w_0}\le 2s$. On the annulus the integrated loss is at most $\mu(\abs{b-w_0}\ge s/2)\log(2s)$ plus the ordinate integral. Thus $U(w_0\pm s)/\log s\to 1$. The same integral bounds $U$ below on bounded segments, using the normalized kernel for distant poles. Every $x_0$ on this line is a nonatom and every joining path crosses it, giving a finite lower bound on the heat height.

Suppose loops about $x_0$ have $\Phi_D<s_1<s_2<W_h(w_0)$ for arbitrarily large $D$. In coordinates centered at $w_0$ take a large good radius $R$ from \S\ref{sec:splitting}. On the intervals $(-\infty,-R]$ and $[R,D/2)$ we have $U>s_2$ and the rational log is nonnegative since $(1+y)^2/(1+2y)=1+y^2/(1+2y)$. With $R$ fixed, the midpoint expansion now gives uniform approximation to the heat phase on the disk. Choose $D$ large enough for this approximation, and perturb the loop transversely within its strict sublevel set. Because the loop encloses $D/2$, its signed crossings of the leftward ray from that point total $\pm 1$. The excluded intervals force every crossing onto $[-R,R]$. Arcs in the disk ending on the same semicircle and closed components contribute zero. Some arc therefore joins opposite semicircles with heat height below $s'$ for a fixed $s_1<s'<s_2$.

At either endpoint of argument $\alpha$, $c=-R^2\cos(2\alpha)/(2h)\ge J(R)-o(1)-s'>1$. Extending radially to $s\ge R$ increases the heat phase by at most
\[
  o_R(1)+\log\left(\frac{s}{R}\right)-c\left(\left(\frac{s}{R}\right)^2-1\right)\le o_R(1),
\]
by \S\ref{sec:splitting}. The two rays lie in opposite sectors of quadratic decay. At large radius they can turn within their sectors to the vertical below $s_2$ by the logarithmic upper bound. This path contradicts $s_2<W_h(w_0)$. Sending $D\to\infty$ and then $r\downarrow 0$ in the disk comparison gives $V\ge W_h$ almost everywhere. Tightness gives full weak convergence, and rotation gives the complex-time law.

For $\mu$ supported in $\abs{z}\le R$, choose a preparation in the disk. Gauss--Lucas keeps the derivative zeros there. For a root multiset $S$ let $F(S)$ be the heat-evolved product at $z$, keeping $N$ fixed. For a one-copy deletion $T=S\setminus\{a\}$ the heat commutator \cite[Lemma~2.2]{ref8} gives
\[
  F(S)=(z-a)F(T)+\frac{\tau}{N}\sum_{b\in T}F(T\setminus\{b\}).
\]
Sum with multiplicities. For $d=\sqrt{\abs{\tau}}>0$ and $\abs{z}>R+2d$, induction gives $\abs{F(S)}>d\abs{F(T)}$ for every deletion. Indeed $\abs{z-a}>2d$, while the sum term costs at most $d\abs{F(T)}$ by induction and $\abs{T}\le N$. The empty product is one. Uniqueness gives the support bounds for every preparation. Alternatively, Grace--Walsh--Szeg\H{o} \cite[Theorem~4.1]{ref5} reduces the symmetric multiaffine disk estimate to a repeated root and the Hermite bound of \S\ref{sec:circle}.

\section{The additive Hall--Ho conjecture}\label{sec:hallho}

In Hall and Ho's polynomial conjecture \cite[Conjecture~1.4]{ref1}, $\mu$ has compact support and $L=\Lip(m)<\infty$. Since $\partial_{\overline{z}}m=\pi\mu$, the input has bounded area density. By \S\ref{sec:splitting} the harmonic-measure hypothesis holds, so Theorem~\ref{thm:universality} gives a common compactly supported law $\nu_\tau$ at every fixed complex time. Denote the ordinary potentials $\int\log\abs{z-b}\,\dd\mu(b)$ and $\int\log\abs{z-b}\,\dd\nu_\tau(b)$ by $U_0$ and $V_\tau$. For $\abs{\tau}L<1$ set $T_\tau(p)=p-\tau m(p)$. Then
\[
  V_\tau(T_\tau(p))=U_0(p)-\frac{1}{2}\Re(\tau m(p)^2),\quad\nu_\tau=(T_\tau)_*\mu.
\]
The spatial gradient of $V_\tau$ has Lipschitz constant at most $L/(1-\abs{\tau}L)$, giving the spatial $C^{1,1}$ regularity specified after \cite[(1.9)]{ref1}. The doubled potential $S=2V_\tau$ \cite[Definition~1.3]{ref1} satisfies $\partial_\tau S=(\partial_zS)^2/2$ in Wirtinger derivatives.

For $\tau=-h$ the phase with ordinary input potential at $w=p+hm(p)$ is stationary at $p$, since $\dd U_0=\Re(m\,\dd z)$. Its change at $p+iy$ is at most $-(1/h-L)y^2/2$ and at $p+x$ at least $(1/h-L)x^2/2$. Every path crosses this horizontal and the vertical is admissible, so the barrier equals the saddle value. The inverse label solves the contraction equation $p=w+\tau m(p)$ \cite[Lemma~4.2]{ref1}, so $T_\tau$ is onto with inverse Lipschitz constant at most $1/(1-\abs{\tau}L)$. Rotation gives the complex-time formula, with ordinary potential constant fixed by $\log\abs{w}+o(1)$ at infinity.

At $\tau=-h$ put $g=\nabla U_0$, $J=\mathrm{diag}(1,-1)$ and $T=T_{-h}$. The characteristic formula and Lipschitz inverse give local Lipschitz continuity of $V_{-h}$. Since $m=Jg$ in real coordinates, differentiation gives weak gradient $g\circ T^{-1}$ almost everywhere. This Lipschitz representative is the classical gradient everywhere. With $H=Dg$, the Hessian at $Tp$ is $H(I+hJH)^{-1}$ almost everywhere. Since $hL<1$ the Jacobian is positive, and $\tr(H\adj(I+hJH))=\tr H$ by expansion and $\tr J=0$. The area formula gives the push-forward, then rotation handles complex time.

For the PDE let $(\tau,w)$ change by $(a,b)$ and $p=T_\tau^{-1}(w)$ by $d$. Writing $\delta m=m(p+d)-m(p)$ gives $d=b+am(p)+(\tau+a)\delta m$, hence $\abs{d}=O(\abs{a}+\abs{b})$ locally. Substituting $U_0(p+d)=U_0(p)+\Re(m(p)d)+O(\abs{d}^2)$ in the potential formula cancels $\Re(\tau m(p)\delta m)$. The differential of $V$ is $\Re(m(p)b+m(p)^2a/2)$, giving $\partial_zS=m(p)$ and $\partial_\tau S=m(p)^2/2$.

\section{The uniform law on a circle}\label{sec:circle}

Uniform angular measure is the disk's harmonic measure from its center. Scale to $R=1$ and rotate to $\tau=-h$. For $0<s<1$ put $j=\lfloor sN\rfloor$, $\xi=e^{2\pi i\sqrt{2}}$ and compare
\[
  P_N=z^N-1,\quad A_N=(z^j-1)(z^{N-j}-\xi).
\]
At degree zero take both polynomials to be one, and use the regular grid whenever $N>0$ and $j=0$. The grids in $A_N$ are disjoint since $\xi$ is not a root of unity. Both root measures tend to uniform angular measure by Riemann sums. For $k/N\to t\in(0,1)$ choose $\max(t,1-t)<s<1$. Eventually only degrees $N$ and $j$ survive differentiation. The product gives limiting mass $s-t$ at zero and $1-s$ uniformly on the circle of radius
\[
  \exp\left(\frac{1}{1-s}\int_0^t\log\left(\frac{s-u}{1-u}\right)\dd u\right)>0.
\]
Indeed its nonzero roots solve $z^{N-j}=\xi(j)_k/(N)_k$, with $(j)_k=j!/(j-k)!$, and their log radius is a Riemann sum. The regular grid gives $(1-t)\delta_0$. Even one derivative of $z^N-1$ has limiting law $\delta_0$, showing why sublinear preservation needs an input hypothesis.

\textbf{Heat acting on a single power.} For $K_j=E_N(-h)z^j$ the generating function $\exp(zu-hu^2/(2N))$ gives $K_{j+1}=zK_j-(hj/N)K_{j-1}$ and $K'_j=jK_{j-1}$. The first recurrence realizes $K_j$ as the characteristic polynomial of the symmetric zero-diagonal tridiagonal matrix with off-diagonals $\sqrt{h\ell/N}$, $1\le\ell<j$. Its zeros lie in $[-2\sqrt{hj/N},2\sqrt{hj/N}]$ by the row sums. The transform $m_j=K'_j/(jK_j)$ satisfies
\[
  \left(h\frac{j}{N}\right)m_j^2+\left(\frac{h}{N}\right)m'_j-zm_j+1=0.
\]
For $j/N\to s>0$, the support bound controls $m'_j$ off the real line, so every limiting transform solves $dm^2-zm+1=0$, $d=hs$, with $m(z)\sim 1/z$ at infinity. Stieltjes inversion gives the semicircle density $\sqrt{4d-x^2}/(2\pi d)$ on $\abs{x}\le 2\sqrt{d}$. Thus $N^{-1}\log\abs{K_j}$ tends locally uniformly off the line to $F_s=sf_{hs}$, or to $F_0=0$ when $s=0$ by the support bound.

Write $w=p+d/p$ with $\abs{p}>\sqrt{d}$ off the band, taking upper boundary values on the band. Integrating $m=1/p$ with the constant fixed at infinity gives
\[
  f_d(w)=\log\abs{p}+\frac{d}{2}\Re(p^{-2}),\quad
  f_d(x)=\frac{1}{2}\log d-\frac{1}{2}+\frac{x^2}{4d}\quad\bigl(\abs{x}\le 2\sqrt{d}\bigr).
\]
At fixed $w$ differentiation gives $\partial_sF_s(w)=\log\abs{p}$ for $d=hs$, also on the band by continuity. The potential increases in both coordinate moduli. Its vertical derivative is positive in the upper half-plane by the integral, and $\Re(1/p)>0$ in the right half-plane since $\Re(w)=(1+d/\abs{p}^2)\Re(p)$. Starting from zero, $f_h(1)$ decreases while $1$ is outside the band since $\partial_hf_h(1)=-1/(2p^2)$. In the band it decreases to $h=1/2$, then increases, with opposite signs at $1$ and $e$. Its unique positive return to zero is $y_*$.

\textbf{Which degrees can dominate?} The input potential $\log^+\abs{w}$ vanishes on the unit circle. Cauchy there bounds every coefficient of a normalized preparation by $e^{o(N)}$. Summing the $N+1$ evolved powers and using compactness of $j/N$ gives $V\le\max_{0\le s\le 1}F_s$ off the real line for every heat log limit. This envelope also occurs for random Kac polynomials \cite[Example~2.3 and Theorem~2.6]{ref6}. We show that for $h\ge y_*$,
\[
  F_s(w)\le G(w)\coloneqq\max(0,f_h(w))\quad(0\le s\le 1).
\]
The endpoint heights are $0$ and $f_h$. For $\abs{w}\le 1$ a positive interior maximum in $s$ would require $\abs{p}=1$ and $\cos(2\arg p)>0$, giving $\abs{w}^2=1+2hs\cos(2\arg p)+(hs)^2>1$. This proves the bound on the disk.

On $\abs{w}=1$, pairing $x$ and $-x$ in the semicircle integral gives $\abs{w^2-x^2}\ge\abs{1-x^2}$, hence $f_h(w)\ge f_h(1)\ge 0$. For real $x\ge 1$ the exterior root $p=(x+\sqrt{x^2-4d})/2$ decreases with $d$ until the band reaches $x$, after which $\abs{p}=\sqrt{d}$ increases. An interior maximum in $s$ requires a downward crossing of $1$, at $x=1+hs\le 2$ with height $(x-1)^2/(2h)$. Since $[1,2]$ is in the full band at $h\ge y_*>1$, the difference $f_h(x)-(x-1)^2/(2h)$ has derivative $(1-x/2)/h\ge 0$ there and starts nonnegative. Thus $F_s\le f_h$ on the exterior real axis by symmetry and monotonicity of $f_h$ in $\abs{x}$. Outside the disk in either open half-plane $F_s-f_h$ is harmonic, nonpositive on the boundary and negative near infinity for $s<1$ by its log slope. The maximum principle finishes the bound, and submean extends $V\le G$ across the line.

\textbf{Recovery for every preparation.} The inverse disk bound of \S\ref{sec:normalization} gives $\max_{\abs{z}\le r+b}V(z)\ge\log r$ for $r>1$. Maximizers escape to infinity, where $f_h(z)=\log\abs{z}+o(1)$, so $\limsup_{\abs{z}\to\infty}(V-f_h)(z)\ge 0$. Outside a disk $V-f_h$ is subharmonic and at most zero. Its removable extension attains zero at infinity, giving equality near infinity. In each half-plane $f_h>0$ is connected by vertical monotonicity and horizontal joins at large height. The strong maximum principle propagates equality there.

If $f_h<0$ anywhere, its negative set is connected and contains zero by coordinate monotonicity. The inverse real Gaussian integral gives
\[
  0\le\max_{x\in\mathbb{R}}\left(V(x)-\frac{x^2}{2h}\right).
\]
To see this, choose input evaluation points tending to zero with normalized logs tending to zero, by local $L^1$ convergence on the unit disk. The compact moving-point estimate bounds the heat logs for bounded real increments, and Gaussian decay dominates their uniform logarithmic growth on the tails by \S\ref{sec:normalization}. The maximum is attained. For $x>0$, $x=p+h/p$ gives $\frac{\dd}{\dd x}(f_h(x)-x^2/(2h))=-\Re(p)/h<0$, also on the band by taking real parts. Thus this branch is at most $f_h(0)<0$ by symmetry. Since $V\le G$, only $x=0$ can attain a nonnegative height, forcing $V(0)=0$. The maximum principle gives $V=0$ throughout the negative set. The remaining zero level off the real line has area zero by nonconstant harmonicity. Hence $V=G$ almost everywhere.

The grid's heat zeros stay in a fixed disk by the deletion bound of \S\ref{sec:heat}, so the charge is compactly supported. Continuity of $G$ and its normalization at infinity identify it everywhere with the ordinary potential. Its zero plateau disappears at $h=e$ because $f_h(0)=(\log h-1)/2$. While present, it changes the charge because the two potentials agree near infinity and differ near zero.

\textbf{Failure below the return time.} For $0<h<y_*$ we have $f_h(1)<0$. Choose $0<s<1/4$ with $hs<1$ and $f_h(1+hs)<0$. At $x=1+hs$ the exterior root for $d=hs$ is $p=1$, giving $F_s(x)=hs^2/2>0$. The strict excess over $G$ persists on a nonreal open set. For the regular grid $K_N-1$ the competing heights are $0,f_h$ and for the two-grid product they are $0,F_s,F_{1-s},f_h$. In either half-plane the heights for each polynomial are harmonic with distinct log slopes at infinity, so ties occupy zero area. On compacts of strict dominance the top term controls the sum exponentially. Subharmonic compactness identifies the two full log limits with the respective maxima. They differ on an open set and agree near infinity, so their difference cannot be entire harmonic. Their charges differ, and \S\ref{sec:normalization} gives weak convergence. For radius $R$ and physical magnitude $h$, dilation gives unit-circle time $h/R^2$ and adds $\log R$ to the potential. Rotation gives the result at complex time.

\end{document}